\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[skip=0.75\baselineskip,indent=0pt]{parskip}
\usepackage{xcolor}
\definecolor{linkblue}{RGB}{0,56,164}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Random Lists and Ramsey Numbers of Odd Cycles},pdfauthor={Samuel Korsky}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\norm}[1]{\lVert #1\rVert_2}
\newcommand{\arxivref}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\makeatletter
\newcommand{\linkeditem}[2]{\def\paperlink##1{\href{#2}{##1}}\def\@biblabel##1{[\paperlink{##1}]}\bibitem{#1}}
\makeatother
\title{Random Lists and Ramsey Numbers of Odd Cycles}
\author{Samuel Korsky}
\date{January 3, 2027}

\begin{document}
{\setlength{\parskip}{0pt}\maketitle}

\smallskip

\begin{abstract}
\noindent We prove Li's conjecture that the $k$-color Ramsey number of the cycle of length $2r+1$ is $o((k!)^{1/r})$ for every fixed $r\ge2$.
\end{abstract}

\section{Introduction}
\label{sec:intro}

For a graph $G$, let $R_k(G)$ be the least $N$ such that every $k$-coloring of the edges of $K_N$ contains a monochromatic copy of $G$. Our main result proves a conjecture of Li~\cite{li} from 2009.

\begin{theorem}\label{thm:main}
For every fixed integer $r\ge2$, as $k\to\infty$,
\[
 R_k(C_{2r+1})=o\left((k!)^{1/r}\right).
\]
\end{theorem}

In the 1970s, Bondy and Erd\H{o}s~\cite{be} and Erd\H{o}s and Graham~\cite{eg} observed that $R_k(C_{2r+1})\ge r2^k+1$. To see this, start with $K_{2r}$ in one color. At each step take two copies of the current coloring and give all edges between them a new color. The new color is bipartite, and each cycle in an old color lies in one copy.

A conjecture attributed to Bondy and Erd\H{o}s predicted equality for all $r\ge2$. Jenssen and Skokan~\cite{js} proved this for fixed $k$ and sufficiently large $r$. For fixed $r$, Day and Johnson~\cite{dj} disproved it by showing that $R_k(C_{2r+1})>2r(2+\delta_r)^{k-1}$ for some $\delta_r>0$ and all sufficiently large $k$.

Steiner~\cite[Theorem~1.7]{steiner} recently proved the superexponential lower bound
\[
 R_k(C_{2r+1})\ge \left(\log^{(r-1)} k\right)^{k/3-o(k)}.
\]
Here $\log^{(j)}$ denotes the $j$-fold iterated natural logarithm. His colorings avoid all monochromatic odd cycles of length at most $2r+1$.

In the other direction, Erd\H{o}s and Graham~\cite[Theorem~7]{eg} proved $R_k(C_{2r+1})\le 2r(k+2)!$. Li~\cite{li} showed that $R_k(C_5)\le\sqrt{18^k k!}$ and obtained the exponent $1/r$ on $k!$ under a regularity assumption on the extremal colorings. Lin and Chen~\cite{lc} proved $R_k(C_{2r+1})\le c_r^k\sqrt{k!}$ for every $r\ge2$.

Fox conjectured that for every $\eps>0$ there is an $r$ such that $R_k(C_{2r+1})\le k^{\eps k}$ for all sufficiently large $k$. Axenovich, Cames van Batenburg, Janzer, Michel and Rundstr\"om~\cite{ax} proved this conjecture by showing that
\[
 R_k(C_{2r+1})\le (4r-2)^k k^{k/r}+1.
\]
Miyazaki, Mulrenin, Pohoata and Zheng~\cite[Remark~2.2]{mm} replaced $k^{k/r}$ by $(k!)^{1/r}$. Huang, Yang and Chen~\cite[Theorem~5]{hyc} then proved
\[
 R_k(C_{2r+1})\le (2r-1)^{k+o(k)}(k!)^{1/r}.
\]
Theorem~\ref{thm:main} removes the exponential factor and shows that the ratio to $(k!)^{1/r}$ tends to zero. For instance, the upper bound for $R_k(C_5)$ drops from $3^{k+o(k)}\sqrt{k!}$ to $o(\sqrt{k!})$. The lower and upper bounds for $\log R_k(C_5)$ still differ in order, ranging from $k\log\log k$ to $k\log k$.

Our starting point is the distance layer argument of~\cite{ax,mm,hyc}. In Section~\ref{sec:color} we show that a counterexample would give a weighted graph in one color in which the first two distance layers of a typical vertex have masses about $h$ and $1$, respectively, with $h\to0$. Any set whose edges can be oriented with maximum outdegree at most $4r^2$ has at most an $h+o(h^2)$ fraction of the total mass.

List vertices at random and select $x$ if the first entry within distance two of $x$ is a neighbor of $x$. Adjacent selected vertices have the same first entry, so we need only control the edges inside a single neighborhood. Sampling in proportion to mass already selects an expected fraction of at least $h-O(h^2)$. How can we gain the last $O(h^2)$?

In Section~\ref{sec:list} we use the initial entries to decide which vertices to sample next. For cycles of length at least seven, it suffices to favor vertices with unusually few early entries at distances one and three, as we show in Section~\ref{sec:long}. For the five-cycle, we first recover the loss of $h^2$ by skipping entries preceded by a neighbor. There is then so little room for improvement that two typical vertices sharing even a small fixed fraction of their neighbors must have almost the same neighbors. In Section~\ref{sec:five} we count triples of neighbors to find enough such pairs for a contradiction.

\section{Reduction to one color}
\label{sec:color}

Fix $r\ge2$. Call a vertex set \emph{admissible} if the edges it spans can be oriented with maximum outdegree at most $4r^2$. For a vertex $x$, let $U_i(x)$ be the union of the layers at distances $i,i-2,\ldots$ from $x$, ending at distance zero or one.

\begin{lemma}\label{lem:layer}
In a graph containing no $C_{2r+1}$, the set $U_i(x)$ is admissible for $0\le i\le r$.
\end{lemma}

\begin{proof}
Distinct layers of the same parity have no edges between them. Take any subset $X$ of layer $i$ in a breadth-first search tree rooted at $x$. Group the edges of $X$ by the last common ancestor of their endpoints in the tree.

Fix an ancestor at depth $i-j$. Split its children into two classes by independent fair coin tosses and retain the edges between descendants of different classes. A path of length $2r+1-2j$ in the retained graph would have its ends in opposite classes. The tree path between them has length $2j$ and all its internal vertices are in earlier layers. Together these paths would form a $C_{2r+1}$.

A graph without a path of length $s$ has at most $(s-1)$ edges per vertex, by successively deleting an endpoint of a longest path. Half the edges in each group survive in expectation. Summing first over ancestors at a given depth and then over depths, we obtain at most $2|X|\sum_{j=1}^i(2r-2j)\le2r^2|X|$ edges in $X$. We can therefore repeatedly delete a vertex of degree at most $4r^2$, orienting its remaining edges outwards.
\end{proof}

Suppose Theorem~\ref{thm:main} fails. Along a sequence $k\to\infty$ we have $k$-colorings on $N\asymp(k!)^{1/r}$ vertices with no monochromatic $C_{2r+1}$. Constants may depend on $r$. We use $\tau$ for any error smaller in absolute value than every fixed inverse power of $k$.

\subsection*{Choosing the weights}

On any induced subgraph, give each vertex $x$ a palette of $j(x)$ colors. We may set aside and orient any edges, and must do so if either endpoint lacks the edge color. Let $d$ be the maximum outdegree of the edges set aside. A small penalty for $d$ will let us remove a color on an entire admissible set.

Put $s=1/\log k$ and $\eps=\exp(-\log^2 k)$. Over all these choices and all $0\le t\le k^{1/r}$, maximize
\[
 e^{-\eps d}\sum_x w_{j(x)},\qquad w_j=(j!)^{-1/r}\exp\left(2sj^{1/r}-s|j^{1/r}-t|\right).
\]
At fixed $t$, removing one color multiplies a vertex weight by $M_j=w_{j-1}/w_j=j^{1/r}+O(s)$, since $j^{1/r}-(j-1)^{1/r}=O(j^{-1/r})$ for $r\ge2$.

Full palettes with $d=0$ and $t=k^{1/r}$ give a value of order $e^{2sk^{1/r}}$. Fix a maximizer and normalize the weights to sum to one. Since $w_j\le2$ for large $k$, we have $d\le\eps^{-1}\log(2N)$ and every vertex has mass at most $e^{-sk^{1/r}}$.

The parameter $t$ concentrates the palette sizes. Each class with $|j^{1/r}-t|>\log^3 k$ has mass at most $\eps$, since moving $t$ to $j^{1/r}$ would multiply its contribution by at least $1/\eps$. Discard these classes.

Also discard the vertices with $j(x)\le b=\lfloor k^{1/(2r)}\rfloor$. There are at most $(k+1)^b$ such palettes. Among vertices with a given palette, a fraction at least $1/(2d+1)$ spans no edges set aside, by greedy coloring since every subgraph of those edges has average degree at most $2d$. This gives a clique in at most $b$ colors, of order at most $2r(b+2)!$ by~\cite[Theorem~7]{eg}. Thus the total mass discarded so far is at most
\[
 (k+1)\eps+(k+1)^b(2d+1)\,2r(b+2)!\,e^{-sk^{1/r}}=\tau.
\]

\subsection*{Edges within layers}

Ignore the edges set aside. A step along an edge changes the parity of the distance from a root unless both endpoints lie in the same layer. In each color, mark an edge if this exception occurs in a layer of index at most $r$ for roots of total mass greater than $\sqrt\eps$. For each root orient the edges within each of its first $r$ layers by Lemma~\ref{lem:layer}. Give a marked edge a direction used for at least half the mass of its witnessing roots. Integrating the outdegree bound over the roots shows that the marked outdegree at any vertex in one color is at most $8r^2/\sqrt\eps$.

Set aside the marked edges. Discard any vertex whose neighbors on edges set aside have total mass greater than $\eps$. Summing over the tails of these edges, the mean of this mass is at most $2(d+8r^2k/\sqrt\eps)e^{-sk^{1/r}}$. Hence this last deletion also costs mass $\tau$.

Let $V$ be the remaining vertex set and $\mu$ its normalized weights. From now on we ignore all edges set aside. We call the layers taken just before marking and then restricted to $V$ the \emph{old layers}. For every surviving edge, the roots for which it lies within one of the first $r$ old layers have mass $\tau$.

\subsection*{Removing a color}

Write $M(x)=M_{j(x)}$, $\ell=\min_{x\in V}M(x)$, $m=\E_\mu\left[M\right]$ and $h=1/m$. Thus $m$ grows at least as a positive power of $k$ and $M=m+O(\log^3 k)$ uniformly. It is convenient to measure a set by the weight it would have after removing one color. Put
\[
 d\nu=m^{r-2}M\,d\mu,\qquad |X|=\nu(X).
\]
Thus $|V|=m^{r-1}$. Errors of mass $\tau$ are still negligible in this measure.

Let $V_c$ be the vertices of $V$ whose palettes contain color $c$. Suppose we can remove $c$ on $X\subseteq V_c$ by deleting a disjoint set $Y$ and setting aside $O_r(1)$ more outgoing edges per vertex. By maximality,
\begin{equation}\label{eq:grow}
 |X|\le m^{r-2}\mu(X\cup Y)+\tau\le\frac{|X|+|Y|}{\ell}+\tau.
\end{equation}
Indeed the weight on $X$ after removing $c$ cannot exceed the old weight on $X\cup Y$ by more than a negligible error. The earlier deletions cost relative weight $\tau$, and the change in the penalty for setting aside edges costs $O_r(\eps k/\sqrt\eps)=\tau$. This gives the first inequality after multiplying by $m^{r-2}$. The second uses $M\ge\ell$.

Thus $(\ell-1)|X|\le |Y|+\tau$. If $X$ is admissible in color $c$, we can take $Y=V_c\setminus X$ by setting aside the edges of color $c$ within $X$, giving $|X|\le m^{r-2}\mu(V_c)+\tau$.

Take the sets $U_i$ from any root in $V_c$. Each edge of color $c$ leaving $U_i$ ends in $U_{i+1}$. By Lemma~\ref{lem:layer} and~\eqref{eq:grow},
\begin{equation}\label{eq:layers}
 |U_r|\le m^{r-2}\mu(V_c)+\tau,\qquad (\ell-1)|U_i|\le |U_{i+1}|+\tau\quad(1\le i<r).
\end{equation}
These inequalities also hold for the old layers since every surviving edge was present before marking.

\subsection*{Choosing the color}

In the current graph of color $c$, write $A_x=U_1(x)$ and $B_x=U_2(x)$ for $x\in V_c$. Thus $A_x$ is the neighborhood of $x$, and $B_x$ consists of $x$ and the vertices at distance two. Put $a_x=|A_x|$ and $b_x=|B_x|$.

At a vertex with $M(x)=\ell$, summing $a_x$ over its colors counts all of $V$ except $x$ and its neighbors on edges set aside. Using~\eqref{eq:layers} for each color gives
\[
 m^{r-1}-\tau\le (\ell+O(s))^r\frac{m^{r-2}}{(\ell-1)^{r-1}}+\tau.
\]
Dividing by $m^{r-2}$ gives $m\le\ell+O(1)$. Thus~\eqref{eq:layers} yields $a_x\le h+O(h^2)$ and $b_x\le\mu(V_c)+O(h)$ in every color.

Choose a color maximizing the mean of $a_x$ on $V_c$ under $\nu$, among colors with $V_c\ne\varnothing$. Summing $\int_{V_c}a_x\,d\nu(x)$ over colors counts all ordered pairs up to mass $\tau$, and $\sum_c|V_c|=\int j\,d\nu$. Hence the chosen mean is at least
\[
 \frac{m^{2r-2}-\tau}{m^{r-2}\E_\mu\left[jM\right]}=h+o(h^2).
\]
Here $j=(M+O(s))^r$ and $\E_\mu\left[M^{r+1}\right]=m^{r+1}+O_r(m^{r-1}\log^6 k)$ by expanding around the mean. Since $b_x\ge(\ell-1)a_x-\tau$, we obtain $\mu(V_c)\ge1-O(h)$. The omitted vertices have mass $O(h)$ and $|M-m|=O(\log^3 k)$, so $\E_\mu\left[M\mid V_c\right]=m+o(1)$.

We work from now on in this one color on $V_c$. Write $n=|V_c|=m^{r-1}(1+O(h))$ and take $x$ with law $\nu/n$ on $V_c$. Put $u_x=a_x/h$ and $D_x=A_x\cup B_x$. We have proved
\begin{equation}\label{eq:regular}
 u_x,b_x\le1+O(h),\qquad \E_x\left[u_x\right]\ge1-o(h),\qquad \E_x\left[|u_x-1|+|b_x-1|\right]=O(h).
\end{equation}
For every admissible set $X$,~\eqref{eq:grow} gives
\begin{equation}\label{eq:cap}
 \frac{|X|}{n}\le\frac{m^{r-2}\mu(V_c)+\tau}{m^{r-2}\mu(V_c)(m+o(1))}=h+o(h^2).
\end{equation}
Finally, for each edge $xy$ the common neighbors of $x,y$ are roots for which this edge lies within the first old layer. Thus
\begin{equation}\label{eq:adjacent}
 |A_x\setminus B_y|\le |A_x\cap A_y|=\tau.
\end{equation}

\section{Choosing the list}
\label{sec:list}

Given a finite or infinite list of vertices, select $x$ if the first entry in $D_x$ exists and lies in $A_x$. Adjacent selected vertices $x,y$ have the same first entry since $A_x\subseteq D_y$ and $A_y\subseteq D_x$. Group the selected vertices by this entry. Each group lies in a neighborhood and there are no edges between groups, so the selection is admissible by Lemma~\ref{lem:layer}.

Call $x$ \emph{untouched} if the list misses $D_x$. No untouched vertex is adjacent to a selected vertex. Thus we may add any admissible set of untouched vertices to the selection.

An infinite list of independent samples from $\nu/n$ selects $x$ with probability $a_x/|D_x|$. We improve on this by changing the sampling probabilities partway through the list.

\subsection*{The continuation}

Start with a \emph{Poisson list} of intensity $\nu$. Take independent Poisson counts of means $\nu(x)$ at the vertices and shuffle the entries uniformly. The sublists inside and outside any set $F$ are independent. The number of entries in $F$ is Poisson of mean $|F|$ and, given their number, the entries are independent samples from the normalized restriction of $\nu$ to $F$.

Let $U(x)$ indicate that $x$ is untouched and $Q(x)$ that no neighbor of $x$ has appeared. For a function $f$ put
\[
 Tf(z)=\frac1h\int_{A_z}f\,d\nu,\qquad Sf(z)=\int_{B_z}f\,d\nu,\qquad Df(z)=\int_{D_z}f\,d\nu.
\]
Thus $T\one=u$, $S\one=b$ and $D=S+hT$. An entry at $z$ selects the untouched vertices in $A_z$, of mass $hTU(z)$. It also rules out each untouched $x\in B_z$, which would otherwise have had probability $hu_x/|D_x|$ of selection under independent sampling. Since $|D_x|$ is typically close to one, this suggests favoring large values of
\[
 R=TU-S(uU).
\]

After seeing the initial list, choose $g$ with $|g|\le1/2$ and append an infinite sequence of independent samples with probabilities proportional to $(1+g)\,d\nu$. For a possibly random function $f$, write $\norm f^2=\E\left[f(x)^2\right]$, averaging over the list and an independent $x$ of law $\nu/n$. The operators $T,S,D$ are symmetric and have bounded row sums by~\eqref{eq:regular}. Thus they have bounded operator norms by Cauchy--Schwarz. For example $(Tf)^2\le uT(f^2)$.

Choose $d_*\ge\max_x|D_x|$ with $d_*=1+O(h)$. For $r=2$ we take $d_*=1+h+O(h^2)$ since $b_x\le1+\tau$ by~\eqref{eq:layers}. In the next lemma, the factor $Q$ keeps the weight of $z$ unchanged if a neighbor of $z$ has already appeared. This will be useful when we skip entries in Section~\ref{sec:five}.

\begin{lemma}\label{lem:list}
The expected fraction of the mass selected, divided by $h$, is at least
\[
 \frac{\E_x\left[u_x\right]}{d_*}+\E\left[g(x)R(x)\right]-O\left((h+\norm{Tg})\norm g\right).
\]
For a sufficiently small fixed $\lambda>0$, taking $g=\lambda QR$ gives a lower bound of
\[
 \frac{\E_x\left[u_x\right]}{d_*}+\frac{\lambda}{2}\norm{QR}^2-O(h^2).
\]
In particular, $\norm{QR}^2=O(h)$.
\end{lemma}

\begin{proof}
Measure the probability of selecting $x$ in units of $h$. The initial list contributes $u_x(1-e^{-|D_x|})/|D_x|$. By the tangent inequality for the reciprocal at $d_*$, the conditional contribution from the continuation is
\[
 U(x)\frac{u_x+Tg(x)}{|D_x|+Dg(x)}\ge U(x)(u_x+Tg(x))\left(\frac1{d_*}-\frac{Dg(x)}{d_*^2}\right)
\]
since $|D_x|\le d_*$. As $\E\left[U(x)\right]=e^{-|D_x|}$ for fixed $x$, the constant terms together give at least $u_x/d_*$. Using symmetry, the linear terms average to
\[
 \E\left[g(x)\left(\frac{TU(x)}{d_*}-\frac{D(uU)(x)}{d_*^2}\right)\right]=\E\left[g(x)R(x)\right]+O(h\norm g).
\]
Here we used $D=S+hT$ and $d_*=1+O(h)$. The remaining term is $O(\norm{Tg}\norm g)$ by Cauchy--Schwarz.

Since $R$ is bounded we may take $g=\lambda QR$. The linear gain is $\lambda\norm{QR}^2$, and the error is $O(h^2+\lambda^2\norm{QR}^2)$. Choose $\lambda$ small and apply~\eqref{eq:regular} and~\eqref{eq:cap}.
\end{proof}

\subsection*{Intersections of neighborhoods}

We use $\norm{QR}^2$ to compare three kinds of intersections. Write $T(x,y)=\one_{A_x}(y)/h$ and $S(x,y)=\one_{B_x}(y)$ for the kernels of $T$ and $S$. Integrating the common variable against $\nu$ gives the products $P=T^2$, $H=TS$ and $I=S^2$, where
\[
 P(x,y)=\frac{|A_x\cap A_y|}{h^2},\qquad H(x,y)=\frac{|A_x\cap B_y|}{h},\qquad I(x,y)=|B_x\cap B_y|.
\]
For kernels write
\[
 \Lambda(K)=\frac1n\iint K(x,y)\,d\nu(x)d\nu(y),\qquad \norm K^2=\Lambda(K\cdot K),
\]
where a dot denotes pointwise multiplication. Expanding $H$ and interchanging integrals gives
\begin{equation}\label{eq:trace}
 \norm H^2=\Lambda(P\cdot I).
\end{equation}

For fixed $z$ write $F_x=D_x\cup A_z$ and $K_z(x)=(T(z,x)-S(z,x)u_x)e^{-|F_x|}$. The product $Q(z)U(x)U(y)$ indicates that the initial list misses $F_x\cup F_y$. Its expectation is $e^{-|F_x|-|F_y|+|F_x\cap F_y|}$, so
\begin{equation}\label{eq:moment}
 \norm{QR}^2=\frac1n\iiint K_z(x)K_z(y)\exp\left(|F_x\cap F_y|\right)\,d\nu(x)d\nu(y)d\nu(z).
\end{equation}
Every term of the exponential series contributes nonnegatively. Indeed $|F_x\cap F_y|^q$ is the inner product of the indicators of $F_x^q$ and $F_y^q$ in product measure. Integration against $K_z(x)K_z(y)$ therefore gives a squared norm. We use the linear term now and a higher term in Section~\ref{sec:five}.

The linear term gives $\norm L^2\le\norm{QR}^2$ for $L(z,v)=\int K_z(x)\one_{F_x}(v)\,d\nu(x)$. If $v\notin A_z$, then $v\in F_x$ precisely when $v\in D_x$. Since $|F_x|,u_x\le2$, the positive term in $L(z,v)$ is at least $e^{-2}H(z,v)$ and the subtracted term is at most $2(SD)(z,v)=2I(z,v)+O(h)$. Thus
\begin{equation}\label{eq:link}
 H(z,v)\le C\big(I(z,v)+h+|L(z,v)|\big)\quad(v\notin A_z),\qquad \norm L^2\le\norm{QR}^2.
\end{equation}
The excluded pairs have mass $\E_x\left[a_x\right]=O(h)$ under $d\nu^2/n$.

\section{Cycles of length at least seven}
\label{sec:long}

Suppose $r\ge3$. Write $B_z^*,C_z$ for the old sets $U_2(z),U_3(z)$. By~\eqref{eq:layers}, $|C_z|\le m+O(1)$.

\begin{lemma}\label{lem:parity}
If $x\in A_z$, then $|B_x\setminus C_z|=\tau$. If $x\in B_z$, then $|B_x\cap C_z|=\tau$.
\end{lemma}

\begin{proof}
We have $|B_x\setminus B_x^*|=\tau$ since each such vertex was joined to $x$ by an edge now set aside. Fix a shortest path of length at most two from $x$ to $z$. For a root $w\in B_x\cap B_x^*$, the old distance along this path starts at zero or two. A step preserving the distance must lie within an old layer of index at most three. By the marking rule, outside a set of roots of mass $\tau$ each step changes parity. Thus $w\in C_z$ exactly when the path has length one.
\end{proof}

Thus almost all the mass of row $z$ of $H$ lies in $C_z$. Indeed,
\[
 \int_{V_c\setminus C_z} H(z,v)\,d\nu(v)=\frac1h\int_{A_z}|B_x\setminus C_z|\,d\nu(x)=\tau.
\]
Similarly the integral of $I(z,v)$ over $C_z$ is negligible. Both estimates hold for the squares since $H,I$ are bounded.

Inside $C_z$, square~\eqref{eq:link} and integrate. The constant term contributes $O(h^2|C_z|)=O(h)$ per row, and $\norm L^2=O(h)$ by Lemma~\ref{lem:list}. The excluded pairs have mass $O(h)$. Thus by~\eqref{eq:trace},
\begin{equation}\label{eq:longoverlap}
 \Lambda(P\cdot I)=\norm H^2=O(h).
\end{equation}

\begin{lemma}\label{lem:union}
If $x,y$ have a common neighbor $z$, then
\[
 h|C_x\cap C_y|\le I(x,y)+|1-b_x|+|1-b_y|+O(h).
\]
\end{lemma}

\begin{proof}
Take $X=C_z\cap(B_x^*\cup B_y^*)$. By Lemma~\ref{lem:parity} and its proof, $X$ contains all but mass $\tau$ of $B_x\cup B_y$. Delete $(C_x\cup C_y)\setminus X$. We can now remove the color on $X$. Indeed, we may set aside its internal edges since $X\subseteq C_z$. Every remaining edge from $X\cap B_x^*$ to a vertex outside $X$ lies in the old second layer from $x$, since an endpoint in the first or third layer would have been deleted. The same holds for $y$, so Lemma~\ref{lem:layer} lets us set aside these edges too.

By~\eqref{eq:grow}, $(m-O(1))(b_x+b_y-I(x,y))\le |C_x\cup C_y|+\tau$. Now use $|C_x|,|C_y|\le m+O(1)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} for $r\ge3$]
Let $Y(z)$ be $|C_z|$ minus the number of initial entries in $C_z$. We favor vertices with positive $Y(z)$. The key is that averaging over neighbors greatly reduces the variance.

Indeed $\norm Y^2=O(m)$ and the independent Poisson counts give $\E\left[Y(x)Y(y)\right]=|C_x\cap C_y|$. Hence
\[
 \norm{TY}^2=\frac1n\iint P(x,y)|C_x\cap C_y|\,d\nu(x)d\nu(y)=O(1).
\]
Here $P$ vanishes unless $x,y$ have a common neighbor. In Lemma~\ref{lem:union} the term with $I$ contributes $O(1)$ by~\eqref{eq:longoverlap}, and the remaining terms contribute $O(1)$ by~\eqref{eq:regular} and the bounded row sums of $P$.

Conditional on $U(x)=1$, the mean of $Y(z)$ is $|C_z\cap D_x|$. By Lemma~\ref{lem:parity}, this is $b_x+O(h)$ for $x\in A_z$ and $O(h)$ for $x\in B_z$. Substituting into $R=TU-S(uU)$, averaging over $z$ of law $\nu/n$ and using~\eqref{eq:regular} gives
\[
 \E\left[Y(z)R(z)\right]=\E_x\left[u_x b_x e^{-|D_x|}\right]+O(h)=e^{-1}+o(1).
\]

We want the gain in Lemma~\ref{lem:list} to dominate both $h$ and the quadratic error. Since $\norm Y=O(h^{-1/2})$ and $\norm{TY}=O(1)$, we take $g=h^{3/4}Y$, truncated to $[-1/2,1/2]$. Since $|C_z|\le m+O(1)$, the Poisson tail bound at deviation $m^{3/4}/2$ makes the mean square truncation error smaller than every power of $h$. Thus $\norm g=O(h^{1/4})$ and $\norm{Tg}=O(h^{3/4})$. Lemma~\ref{lem:list} gives an expected fraction of at least $h+(e^{-1}+o(1))h^{7/4}-O(h^2)$, contradicting~\eqref{eq:cap}.
\end{proof}

\section{The five-cycle}
\label{sec:five}

Suppose $r=2$. Then $n=m+O(1)$, and every admissible set has mass at most $1+\tau$ by~\eqref{eq:grow}. We first complete a partial selection with untouched vertices in $B_v$. This bounds the overlaps we will need when we skip entries in the list.

\begin{lemma}\label{lem:overlap}
We have $\norm I^2+\norm H^2=O(h)$.
\end{lemma}

\begin{proof}
Fix $v$. We want to leave as much of $B_v$ untouched as possible, so we sample $z$ less often when $B_z$ has a large intersection with $B_v$. Take a Poisson list of intensity $f\,d\nu$, where $f(z)=1-I(v,z)/2$. Stop here and add all untouched vertices of $B_v$ to the selection. The expected mass is
\[
 h\int Tf(x)\frac{1-e^{-Df(x)}}{Df(x)}\,d\nu(x)+\int_{B_v}e^{-Df(x)}\,d\nu(x).
\]
Since $Df\le1+O(h)$ and $\int Tf\,d\nu=\int fu\,d\nu=n+O(1)$ by~\eqref{eq:regular} and the bounded row sums of $I$, the first term is at least $1-e^{-1}-O(h)$.

For the second term, $Df(x)\le1+O(h)-\tfrac12\int_{B_x}I(v,z)\,d\nu(z)$. Using $e^{-t}\ge e^{-1}(2-t)$ and interchanging the integrals gives
\[
 \int_{B_v}e^{-Df(x)}\,d\nu(x)\ge e^{-1}\left(b_v+\frac12\int I(v,z)^2\,d\nu(z)\right)-O(h).
\]
The sum of the two terms is at most $1+\tau$. Average over $v$ and use $\E_v\left[b_v\right]=1+O(h)$ to get $\norm I^2=O(h)$. The estimate for $H$ follows from~\eqref{eq:link} since $nh^2=O(h)$ and the excluded pairs have mass $O(h)$.
\end{proof}

\begin{lemma}\label{lem:skip}
We have $\norm{QR}^2=o(h)$.
\end{lemma}

\begin{proof}
Return to the list of Lemma~\ref{lem:list} with $g=\lambda QR$. Since $d_*=1+h+O(h^2)$, the expected fraction selected is at least
\[
 h-h^2+\frac{\lambda h}{2}\norm{QR}^2-o(h^2).
\]
Now skip every entry preceded by a neighbor, even if that neighbor was itself skipped. Every vertex already selected remains selected. Indeed, if $y\in A_v$ is the first entry in $D_v$, none of its neighbors can precede it since $A_y\subseteq D_v$. By~\eqref{eq:cap} it suffices to show that skipping gains an expected fraction of at least $(1-o(1))h^2$.

To gain a new selection at $v$, consider
\[
 z\in B_v,\qquad w\in A_z\setminus D_v,\qquad y\in A_v\setminus A_z.
\]
Require that the first three entries in $F=D_v\cup A_z$ be $w,z,y$ in that order. Originally $z$ prevents selection of $v$. Now $w$ makes us skip $z$, and $y$ survives since its only predecessor in $D_v$ is $z$, which is not its neighbor. For fixed $v$ these events are disjoint since $z,y$ are the first two entries in $D_v$ and then $F$ determines $w$.

For $g=0$ the probability is $\nu(w)\nu(z)\nu(y)/|F|^3$ even given the number of initial entries in $F$. Averaging the numerator over $v$ gives $h^2$ times the measure
\begin{equation}\label{eq:path}
 d\pi=\frac1n T(y,v)S(v,z)T(z,w)\,d\nu(y)d\nu(v)d\nu(z)d\nu(w).
\end{equation}
Before the exclusions this measure has mass $\E_v\left[u_v Su(v)\right]=1+O(h)$ by~\eqref{eq:regular}. Its four marginals are bounded by a constant times $\nu/n$ since $T,S$ have bounded row sums.

Restricting to $b_v\ge1/2$ costs $O(h)$ by~\eqref{eq:regular}. Excluding $y\in A_z$ and $w\in D_v$ also costs $O(h)$ since
\[
 \int_{B_v}|A_v\cap A_z|\,d\nu(z)\le\int_{A_v}a_y\,d\nu(y)=O(h^2)
\]
and $\int_{B_v}|B_v\cap A_z|\,d\nu(z)\le8r^2 b_v\max_x\nu(x)=\tau$ by orienting the edges inside $B_v$. Each integral enters the bound with a factor $O(1/h)$ from $T$. Thus $1/2\le|F|\le1+O(h)$ on the remaining choices, giving the required gain for $g=0$.

Now use $g=\lambda QR$. Condition on the number $i$ of initial entries in $F$. For $i\ge3$ nothing changes. For $i<3$, suppose these $i$ entries agree with the prescribed triple. Given the initial list, the probability of each required continuation draw $p$ within $F$ changes by a factor
\[
 \frac{1+g(p)}{1+|F|^{-1}\int_F g\,d\nu}=1+O\left(|g(p)|+(D|g|)(v)+h\right).
\]
Here $|A_z|=O(h)$. The conditional probability ratio is the expectation of the product of at most three bounded factors. As $|F|^{-3}\le8$, it suffices to show that for each $i$ the absolute errors have mean $o(1)$ under~\eqref{eq:path}.

Since $g$ depends only on counts, we can compute it by inserting the $i$ prescribed entries into a fresh Poisson list conditioned to miss $F$. For absolute errors we can drop this conditioning at a cost of at most $e^{|F|}\le e^2$. For $i=0$ use the marginal bounds and $\norm g=O(\sqrt h)$.

For $i=1,2$, let $\widetilde g$ be the function after insertion in the unconditioned list. Inserting $w$ forces $Q(z)=0$, so $\widetilde g(z)=0$. Moreover $\E\left[\int \widetilde g^2\,d\nu\right]=O(1)$ uniformly in $z,w$. Indeed, before insertion this expectation is $n\norm g^2=O(1)$. Each insertion at $x$ changes $U,Q$ only on $D_x$, of bounded mass. Thus the change in $g=\lambda Q(TU-S(uU))$ has bounded $L^2(\nu)$ norm by the operator bounds and the boundedness of $R$.

For fixed $z,w$, the function $\widetilde g$ is independent of $y,v$. Integrating $|\widetilde g(y)|+(D|\widetilde g|)(v)$ against $T(y,v)S(v,z)\,d\nu(y)d\nu(v)$ gives at most $2(J|\widetilde g|)(z)$, where $J=S(T+D)=(1+h)H^{\mathsf T}+I$. Cauchy--Schwarz and the preceding bound give
\[
 \E\left[(J|\widetilde g|)(z)\right]\le C\left(\int J(z,x)^2\,d\nu(x)\right)^{1/2}.
\]
Averaging against $T(z,w)\,d\nu(z)d\nu(w)/n$ gives $O(\norm J)=O(\sqrt h)$ by Cauchy--Schwarz and Lemma~\ref{lem:overlap}. This proves the claimed gain.
\end{proof}

\subsection*{Counting triples of neighbors}

Write $p(x,y)=hP(x,y)=|A_x\cap A_y|/h$. Two applications of~\eqref{eq:grow} give
\begin{equation}\label{eq:geometry}
 p(x,y)\le I(x,y)+O(h),\qquad H(x,y)+I(x,y)\le1+O(h).
\end{equation}
For the first, remove the color on $A_x\cap A_y$ by deleting its external neighbors, all in $D_x\cap D_y$, and setting aside its internal edges. For the second, remove the color on $A_x\cap B_y$ by deleting $D_x\setminus B_y$ and setting aside the remaining edges within $B_y$. Use $h(\ell-1)=1+O(h)$ in both estimates.

\begin{lemma}\label{lem:pairs}
There is a constant $c>0$ such that for every fixed positive integer $q$ and all sufficiently large $k$,
\[
 \Lambda(P\cdot I^q)\ge ch,
\]
where powers inside $\Lambda$ are pointwise.
\end{lemma}

\begin{proof}
First we show that two typical vertices sharing a positive fraction of their neighbors must have almost identical second neighborhoods. By~\eqref{eq:link} and Lemma~\ref{lem:skip}, $\norm L^2=o(h)$. By~\eqref{eq:regular}, Lemma~\ref{lem:overlap} and Markov's inequality, we may choose a set of good vertices of mass $(1-o(1))n$ on which, uniformly,
\[
 u_z=1+o(1),\qquad \int H(z,x)^2\,d\nu(x)=o(1),\qquad \int L(z,x)^2\,d\nu(x)=o(h).
\]

Let $z,w$ be good and suppose $p(z,w)\ge\eta$ for some fixed $\eta>0$. For each $v\in A_w$, all but negligible mass of $A_w$ lies in $B_v$ by~\eqref{eq:adjacent}. Thus $H(z,v)\ge\eta-o(1)$. On the other hand, by Cauchy--Schwarz,
\[
 \int_{A_w}I(z,v)\,d\nu(v)=h\int_{B_z}H(w,x)\,d\nu(x)=o(h).
\]
Also $\int_{A_w}|L(z,v)|\,d\nu(v)=o(h)$. Integrating~\eqref{eq:link} over $A_w\setminus A_z$ now gives $|A_w\setminus A_z|=o(h)$. Hence $p(z,w)=1+o(1)$ and~\eqref{eq:geometry} gives $I(z,w)=1+o(1)$.

It remains to find enough such pairs. Let $G$ indicate the good vertices and count triples of neighbors of a good vertex by setting
\[
 W(x,y,v)=\int G(z)T(z,x)T(z,y)T(z,v)\,d\nu(z).
\]
Integrate over the triples with $W>0$ using $d\sigma=d\nu^3/n$, and write $P=P(x,y)$. Then $\int W\,d\sigma=\E_z\left[G(z)u_z^3\right]=1+o(1)$. On these triples $P>0$, $y\in D_x$ and $v\in D_x\cap D_y$. H\"older's inequality gives
\[
 \left(\int W\,d\sigma\right)^3\le\int W^2\,d\sigma\int P\,d\sigma\int\frac{W}{P}\,d\sigma.
\]
The second factor is at most $\Lambda(P\cdot(I+4h))=O(h)$ by~\eqref{eq:trace} and Lemma~\ref{lem:overlap}, since $|D_x\cap D_y|\le I(x,y)+4h$. The third is $O(1)$ since $\int W(x,y,v)\,d\nu(v)\le2P(x,y)$ and $|D_x|\le2$. Expanding the first factor counts pairs of good vertices with three common neighbors. Thus for some $c_0>0$,
\[
 \frac1n\iint G(z)G(w)P(z,w)^3\,d\nu(z)d\nu(w)=\int W^2\,d\sigma\ge\frac{c_0}{h}.
\]
By~\eqref{eq:geometry}, $h\Lambda(P\cdot P)\le\Lambda(P\cdot I)+O(h)=O(h)$. Thus pairs with $p<\eta$ contribute only $O(\eta/h)$ to the cube integral. Fix $\eta$ small enough that the remaining good pairs contribute at least $c_0/(2h)$. Since $P\le2/h$, these pairs have mass at least $c_0 h/8$ under $P\,d\nu^2/n$. On them $I=1+o(1)$ uniformly, so $I^q\ge1/2$ for every fixed $q$ once $k$ is large enough. We may take $c=c_0/16$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} for $r=2$]
We use a high power to isolate the pairs with $I$ close to one. Take the term of degree $q\ge3$ in~\eqref{eq:moment}, with $q$ fixed. Recall that $F_x=D_x\cup A_z$, so
\[
 I(x,y)\le |F_x\cap F_y|\le I(x,y)+6h.
\]
Expand $K_z(x)K_z(y)$, keep the product of the two $T$ terms and subtract the two mixed terms. Integrating in $z$ gives $P$ from the first product and $H$ and its transpose from the mixed terms, with the exponential and $u$ factors bounded using $|F_x|\le2$ and $u_x\le2$. Thus by Lemma~\ref{lem:skip},
\[
 o(h)=q!\,\norm{QR}^2\ge e^{-4}\Lambda(P\cdot I^q)-4\Lambda\big(H\cdot(I+6h)^q\big).
\]
The first term on the right is at least $ce^{-4}h$ by Lemma~\ref{lem:pairs}. By~\eqref{eq:geometry} and $\max_{0\le t\le1}(1-t)t^{q-2}\le1/(q-1)$, we have $H(I+6h)^{q-2}\le1/(q-1)+o(1)$ pointwise. Moreover $\norm{I+6h}^2=O(h)$ by Lemma~\ref{lem:overlap} and $n=m+O(1)$. Choosing $q$ sufficiently large and then letting $k\to\infty$ gives a contradiction.
\end{proof}

\end{document}